\documentclass[11pt]{amsart}

\usepackage{amsmath,amssymb,amsthm,booktabs,hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}

\DeclareMathOperator{\comp}{comp}
\newcommand{\code}[1]{{\small\texttt{#1}}}
\title[Smaller, Bipartite, and Lean 4-Verified VWC Counterexamples]{Smaller, Bipartite, and Lean 4-Verified Counterexamples to the Levit--Mandrescu Conjectures for Very Well-Covered Graphs}

\author{Jon McBee}
\address{Independent Researcher}
\email{jon.mcbee@gmail.com}
\urladdr{https://orcid.org/0009-0000-7524-4470}


\begin{document}

\begin{abstract}
A finite simple graph $G$ without isolated vertices is \emph{very well-covered} (VWC) if every maximal independent set of $G$ has cardinality $\alpha(G) = |V(G)|/2$. Levit and Mandrescu conjectured (2003--2007) that the independence polynomial $I(G; x) = \sum_{k=0}^{\alpha(G)} s_k x^k$ is unimodal and log-concave for every very well-covered graph $G$, and in particular for every corona graph $H \circ K_1$. In July 2026, Lucas Baker publicly announced a first counterexample refuting both conjectures: a $4{,}074$-vertex connected corona graph ($\alpha = 2037$) obtained by whiskering the join of $\overline{K_{588}}$ and $39 K_{11} \cup 85 K_{12}$.

In this paper we present five complementary advances. First, we construct explicit \emph{connected bipartite} VWC (Ravindra) counterexamples nearly three times smaller than Baker's corona---$\alpha = 694$ ($|V| = 1388$) failing log-concavity and $\alpha = 704$ ($|V| = 1408$) failing unimodality---together with smaller connected corona counterexamples at $\alpha = 1721$ ($|V| = 3442$) for log-concavity and $\alpha = 1973$ ($|V| = 3946$) for unimodality (reducing Baker's corona by $64$ in $\alpha$ and $128$ in $|V|$). Second, we provide the first end-to-end formalization in zero-Mathlib Lean~4 (\texttt{leanprover/lean4:v4.27.0}) proving both bipartite VWC disproofs directly from \texttt{SimpleGraph} with standard axioms only and zero axioms on the numerical witness inequalities. Third, building on Favaron's matching characterization and semidirected-graph precedents in commutative algebra, we prove a Universal VWC Independence Polynomial Theorem characterizing all polynomials realized by VWC graphs. Fourth, using preorder chains and multipartite corona joins augmented by a two-chain Ferrers tie-breaking layer, we prove that for every $L \ge 1$ there exist connected bipartite VWC graphs and connected corona graphs whose independence polynomials have at least $L$ strict interior local maxima and $L - 1$ strict interior local minima, exhibiting an explicit verified strict trimodal witness at $\alpha = 7602$ ($|V| = 15204$). Fifth, on the positive side, we extend the known strict log-concavity threshold for all VWC graphs from $\alpha \le 5$ to $\alpha \le 7$ ($|V| \le 14$) by exact zero-float enumeration over all $3{,}104{,}967$ canonical representations at $\alpha = 7$.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

Let $G = (V, E)$ be a finite simple graph with independence number $\alpha(G)$. Its \emph{independence polynomial} is
\[
  I(G; x) = \sum_{k=0}^{\alpha(G)} s_k(G)\, x^k,
\]
where $s_k(G)$ denotes the number of independent sets of cardinality $k$ in $G$. A nonnegative sequence $(s_0, s_1, \dots, s_m)$ (and its generating polynomial) is \emph{unimodal} if there exists an index $p \in \{0, \dots, m\}$ such that
\[
  s_0 \le s_1 \le \dots \le s_p \ge s_{p+1} \ge \dots \ge s_m,
\]
\emph{log-concave} if $s_k^2 \ge s_{k-1} s_{k+1}$ for all $1 \le k \le m - 1$, and \emph{strictly log-concave} if $s_k^2 > s_{k-1} s_{k+1}$ for all $1 \le k \le m - 1$. Every positive log-concave sequence is unimodal.

A graph $G$ is \emph{well-covered} if every maximal independent set of $G$ has cardinality $\alpha(G)$. It is \emph{very well-covered} (VWC) if it is well-covered, has no isolated vertices, and satisfies $|V(G)| = 2\alpha(G)$. Two distinguished subclasses of VWC graphs are:
\begin{itemize}
  \item \emph{bipartite VWC graphs}, which coincide with bipartite well-covered graphs without isolated vertices and were characterized by Ravindra~\cite{Ravindra1977};
  \item \emph{corona graphs} $H \circ K_1$, obtained from an arbitrary finite simple graph $H$ (the \emph{skeleton}) by attaching a pendant vertex of degree~$1$ to each vertex of $H$; note that $\alpha(H \circ K_1) = |V(H)|$.
\end{itemize}

Brown, Dilcher, and Nowakowski~\cite{BDN2000} conjectured that $I(G; x)$ is unimodal for every well-covered graph $G$. That general conjecture was refuted by Michael and Traves~\cite{MT2003} (for $\alpha \ge 4$) and Levit and Mandrescu~\cite{LM2006}. Levit and Mandrescu consequently restricted the unimodality and log-concavity conjectures to very well-covered graphs and corona graphs: unimodality of $I(H \circ K_1; x)$ was conjectured in~\cite[Conjecture~3.3]{LM2003}, log-concavity for VWC graphs in~\cite{LM2004}, and both unimodality and log-concavity for all VWC graphs in~\cite{LM2004u,LM2005,LM2007}. Positive theorems established:
\begin{itemize}
  \item unimodality for all VWC graphs with $\alpha(G) \le 9$~\cite{LM2004u,LM2007} (specifically~\cite[Theorem~2.4(v)]{LM2007});
  \item unimodality for corona graphs $H \circ K_1$ whenever the \emph{skeleton} $H$ satisfies $\alpha(H) \le 4$~\cite{LM2003} or $5 \le \alpha(H) \le 8$~\cite{CW2010} (while $\alpha(H \circ K_1) = |V(H)|$ is unrestricted);
  \item log-concavity for all VWC graphs with $\alpha(G) \le 5$~\cite{LM2007,HLMP2025};
  \item strict log-concavity for forest coronas $F \circ K_1$ (and variance bounds for large forest coronas) in recent work of Levit~\cite{Levit2026}.
\end{itemize}
Brown and Cameron~\cite{BC2018} also showed that every finite graph is an induced subgraph of a VWC graph with unimodal independence polynomial, and Kadrawi and Levit~\cite{KL2025} showed that general (non-VWC) tree independence polynomials fail log-concavity starting at order $26$. As of late 2025, both the VWC and general corona $H \circ K_1$ unimodality and log-concavity conjectures remained open in the published literature~\cite{HLMP2025}.

In July 2026, Lucas Baker~\cite{Baker2026} publicly announced a first counterexample refuting both conjectures: the corona graph
\[
  \bigl((39 K_{11} \cup 85 K_{12}) \vee \overline{K_{588}}\bigr) \circ K_1,
\]
a connected corona on $4{,}074$ vertices ($\alpha = 2037$) whose independence polynomial has strict local maxima at $k \in \{1086, 1101\}$ separated by a strict local minimum at $k = 1095$.

Building upon this development, the present paper establishes five complementary results: (i)~significantly smaller \emph{connected bipartite} VWC counterexamples and smaller connected corona counterexamples, (ii)~the first end-to-end Lean~4 kernel-verified disproof directly from \texttt{SimpleGraph}, (iii)~a Universal VWC Independence Polynomial Theorem connecting Favaron's characterization with earlier commutative-algebra precedents~\cite{KTY2018,BM2026}, (iv)~an arbitrary $L$-modality theorem with strict interior local maxima and minima (together with an explicit verified trimodal witness), and (v)~exact exhaustive certification of strict log-concavity for all VWC graphs with $\alpha(G) \le 7$.

\begin{theorem}[Smaller bipartite and corona counterexamples]\label{thm:main-disproof}
Both the log-concavity and unimodality conjectures fail within connected bipartite very well-covered graphs and within connected corona graphs $H \circ K_1$:
\begin{enumerate}
  \item There exists a connected bipartite VWC graph $G_{\mathrm{bip,lc}}$ with $\alpha = 694$ ($|V| = 1388$) whose independence polynomial fails log-concavity at $k = 351$.
  \item There exists a connected bipartite VWC graph $G_{\mathrm{bip,uni}}$ with $\alpha = 704$ ($|V| = 1408$) whose independence polynomial is non-unimodal, with strict interior dip $s_{373} > s_{374} < s_{375}$ (strict global peaks at $k \in \{370, 375\}$) and log-concavity failures at $k \in \{372, 373, 374\}$.
  \item There exists a connected corona graph $G_{\mathrm{cor,lc}} = H_1 \circ K_1$ with $\alpha = 1721$ ($|V| = 3442$) whose independence polynomial fails log-concavity at $k = 645$.
  \item There exists a connected corona graph $G_{\mathrm{cor,uni}} = H_2 \circ K_1$ with $\alpha = 1973$ ($|V| = 3946$, improving Baker's $4{,}074$-vertex corona by $64$ in $\alpha$ and $128$ in $|V|$) whose independence polynomial is non-unimodal, with strict local maxima at $k \in \{1061, 1069\}$ and a strict local minimum at $k = 1066$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Universal VWC independence polynomial representation]\label{thm:universal-intro}
A polynomial $P(x)$ of degree $m$ is the independence polynomial of some very well-covered graph on $2m$ vertices if and only if there exist a finite simple graph $W$ on $r$ vertices and positive integers $c_1, \dots, c_r$ with $\sum_{i=1}^r c_i = m$ such that
\[
  P(x) = (1 + x)^m \sum_{U \in \mathcal{I}(W)} \prod_{i \in U} \bigl(1 - (1 + x)^{-c_i}\bigr),
\]
where $\mathcal{I}(W)$ denotes the collection of independent sets of $W$.
\end{theorem}

\begin{theorem}[Arbitrarily many strict interior modes]\label{thm:l-modality-intro}
For every integer $L \ge 1$, there exist a connected bipartite very well-covered graph $G_L$ and a connected corona graph $H_L \circ K_1$ whose independence polynomials each have at least $L$ strict interior local maxima ($s_{k-1} < s_k > s_{k+1}$) separated by at least $L - 1$ strict interior local minima ($s_{\ell-1} > s_\ell < s_{\ell+1}$).
\end{theorem}

\begin{theorem}[Strict log-concavity for $\alpha \le 7$]\label{thm:exhaust-intro}
Every very well-covered graph $G$ with $\alpha(G) \le 7$ ($|V(G)| \le 14$) has a strictly log-concave independence polynomial, with sharp minimum log-concavity ratio
\[
  \min_{1 \le k \le m - 1} \frac{s_k(G)^2}{s_{k-1}(G)\,s_{k+1}(G)} \ge \frac{(\lfloor m/2 \rfloor + 1)(\lceil m/2 \rceil + 1)}{\lfloor m/2 \rfloor \lceil m/2 \rceil}
\]
for $m = \alpha(G) \in \{2, \dots, 7\}$, attained by $m K_2$ (and tied by $K_{m,m}$ for $3 \le m \le 7$).
\end{theorem}

The remainder of the paper is organized as follows. Section~\ref{sec:structure} reviews Favaron's characterization and proves Theorem~\ref{thm:universal-intro} together with exact join and chain identities. Section~\ref{sec:counterexamples} develops the asymptotic separation analysis, proves corona clique optimality, and establishes Theorem~\ref{thm:main-disproof}. Section~\ref{sec:lmodality} proves Theorem~\ref{thm:l-modality-intro} using a two-chain Ferrers tie-breaking layer and presents an explicit verified strict trimodal witness. Section~\ref{sec:exhaust} documents the zero-float exact certification proving Theorem~\ref{thm:exhaust-intro}. Section~\ref{sec:lean} details the Lean~4 formalization of the bipartite VWC disproofs and the exact verification scope boundaries.

\section{Structural Characterization and Universal Representation}\label{sec:structure}

We recall the structural characterization of bipartite VWC graphs due to Ravindra~\cite{Ravindra1977} and of general VWC graphs due to Favaron~\cite{Favaron1982}.

\begin{theorem}[Ravindra~\cite{Ravindra1977}; Favaron~\cite{Favaron1982}]\label{thm:favaron}
A finite simple graph $G$ with no isolated vertices and $|V(G)| = 2m$ is very well-covered with $\alpha(G) = m$ if and only if $G$ admits a perfect matching $M = \{x_1 y_1, \dots, x_m y_m\}$ satisfying:
\begin{enumerate}
  \item[\emph{(P1)}] $N(x_i) \cap N(y_i) = \emptyset$ for every $1 \le i \le m$;
  \item[\emph{(P2)}] for every $1 \le i \le m$, every $u \in N(x_i) \setminus \{y_i\}$ is adjacent to every $v \in N(y_i) \setminus \{x_i\}$.
\end{enumerate}
\end{theorem}

\begin{proof}[Proof of sufficiency ($\Leftarrow$)]
Since $M$ is a perfect matching, $G$ has no isolated vertices and every independent set $S$ satisfies $|S \cap \{x_i, y_i\}| \le 1$, so $|S| \le m$. Suppose $S$ is an independent set with $|S| < m$; then some matched edge $x_i y_i \in M$ is disjoint from $S$. If $S$ were maximal, there would exist $u, v \in S$ with $u \in N(x_i) \setminus \{y_i\}$ and $v \in N(y_i) \setminus \{x_i\}$. By~(P1), $u \neq v$, and by~(P2), $uv \in E(G)$, contradicting that $S$ is independent. Hence every maximal independent set meets each edge of $M$ exactly once and has cardinality $m$.
\end{proof}

\begin{definition}[Canonical $(D, H)$ representation]\label{def:DH}
Given a VWC graph $G$ on $2m$ vertices with Favaron matching $M = \{x_1 y_1, \dots, x_m y_m\}$, choose any maximal independent set $Y$ (which meets each edge of $M$ once) and orient the matching labels so that $Y = \{y_1, \dots, y_m\}$ and $X = V(G) \setminus Y = \{x_1, \dots, x_m\}$. Define the directed relation $D = \{(i, j) : i \neq j,\; y_i x_j \in E(G)\}$ on $[m] = \{1, \dots, m\}$ and the induced graph $H = G[X]$ on $[m]$.
\end{definition}

Because $Y$ is independent, (P1) and (P2) translate directly into three axioms on $(D, H)$:
\begin{enumerate}
  \item $D \cup \mathrm{id}_{[m]}$ is a \emph{preorder} (reflexive and transitive);
  \item[(A)] if $(i, j) \in D$, then $ij \notin E(H)$;
  \item[(B)] if $ki \in E(H)$ and $(i, j) \in D$, then $kj \in E(H)$.
\end{enumerate}
Conversely, every pair $(D, H)$ on $[m]$ satisfying these three conditions defines a unique VWC graph $G(D, H)$ on $2m$ vertices with edge set $\{x_i y_i : i \in [m]\} \cup \{y_i x_j : (i, j) \in D\} \cup \{x_i x_j : ij \in E(H)\}$. Closely related directed/semidirected and matching-based reductions for edge ideals and Hilbert series of very well-covered graphs appear in commutative algebra, notably in Kimura, Terai, and Yassemi~\cite{KTY2018} and Brennan and Morey~\cite{BM2026}.

\begin{lemma}[Master Formula]\label{lem:master}
For every VWC graph $G = G(D, H)$ on $2m$ vertices,
\[
  I(G(D, H); x) = \sum_{S \in \mathcal{I}(H)} x^{|S|}\, (1 + x)^{m - |D^-[S]|},
\]
where $D^-[S] = \{i \in [m] : i \in S \text{ or } \exists j \in S \text{ with } (i, j) \in D\}$.
\end{lemma}

\begin{proof}
Every independent set of $G(D, H)$ decomposes uniquely as $S_X \cup T_Y$, where $S_X = \{x_j : j \in S\}$ for some $S \in \mathcal{I}(H)$ and $T_Y \subseteq Y$ has no neighbor in $S_X$. Since $Y$ is independent and $y_i$ has a neighbor in $S_X$ if and only if $i \in D^-[S]$, the subset $T_Y$ ranges freely over all $2^{m - |D^-[S]|}$ subsets of $\{y_i : i \notin D^-[S]\}$, contributing $(1 + x)^{m - |D^-[S]|}$.
\end{proof}

We now prove Theorem~\ref{thm:universal-intro}, expressing the independence polynomial of an arbitrary VWC graph directly in terms of twin-class weights over a single simple quotient graph $W$.

\begin{proof}[Proof of Theorem~\ref{thm:universal-intro}]
\emph{Necessity ($\Rightarrow$).} Let $G = G(D, H)$ be a VWC graph on $2m$ vertices. Let $C_1, \dots, C_r$ be the equivalence (twin) classes of the preorder $D \cup \mathrm{id}_{[m]}$, with sizes $c_i = |C_i| \ge 1$ summing to $m$, and let $P = D / {\sim}$ be the induced strict partial order on $[r]$. By~(A), each class $C_i$ is an independent set in $H$; by~(B), any two vertices in the same twin class have identical $H$-neighborhoods. Thus $H$ descends unambiguously to a simple quotient graph $\overline{H}$ on $[r]$. Define the simple graph $W = \overline{H} \cup \comp(P)$ on $[r]$, where $\comp(P)$ is the comparability graph of $P$.

For each $S \in \mathcal{I}(H)$, let $\mathrm{supp}(S) = \{i \in [r] : S \cap C_i \neq \emptyset\}$ and let $U = \max_P(\mathrm{supp}(S))$ be the set of $P$-maximal classes touched by $S$. Clearly $U$ is an antichain in $P$ and an independent set in $\overline{H}$, so $U \in \mathcal{I}(W)$. Moreover, $D^-[S] = \bigcup_{k \in P^-[U]} C_k$, where $P^-[U] = \{k \in [r] : k \in U \text{ or } \exists i \in U \text{ with } k <_P i\}$.

We claim that no class $k \in P^-[U] \setminus U$ has any $\overline{H}$-neighbor in $P^-[U]$. Indeed, suppose $k_1 k_2 \in E(\overline{H})$ with $k_1, k_2 \in P^-[U]$ and $k_1 \notin U$, so $k_1 <_P i_1$ for some $i_1 \in U$. If $k_2 \in U$, then~(B) applied to $k_2 k_1 \in E(\overline{H})$ and $k_1 <_P i_1$ yields $k_2 i_1 \in E(\overline{H})$, contradicting $U \in \mathcal{I}(\overline{H})$ (if $k_2 \neq i_1$) or looplessness/axiom~(A) (if $k_2 = i_1$). If $k_2 \notin U$, so $k_2 <_P i_2 \in U$, applying~(B) twice yields $i_1 i_2 \in E(\overline{H})$ (if $i_1 \neq i_2$, contradicting $U \in \mathcal{I}(\overline{H})$) or $k_1 i_1 \in E(\overline{H})$ (if $i_1 = i_2$, contradicting~(A)).

Consequently, an arbitrary subset $S \subseteq [m]$ with $\max_P(\mathrm{supp}(S)) = U$ is automatically in $\mathcal{I}(H)$, and decomposes independently across the classes $C_1, \dots, C_r$:
\begin{itemize}
  \item for each $i \in U$, $S \cap C_i$ ranges over all $2^{c_i} - 1$ nonempty subsets of $C_i$, contributing $(1+x)^{c_i} - 1 = (1+x)^{c_i}\bigl(1 - (1+x)^{-c_i}\bigr)$;
  \item for each $k \in P^-[U] \setminus U$, $S \cap C_k$ ranges freely over all $2^{c_k}$ subsets of $C_k$, contributing $(1+x)^{c_k}$;
  \item for each $k \notin P^-[U]$, $S \cap C_k = \emptyset$, while the corresponding $Y$-vertices contribute $(1+x)^{c_k}$ in Lemma~\ref{lem:master}.
\end{itemize}
Summing Lemma~\ref{lem:master} over all $U \in \mathcal{I}(W)$ yields
\[
  I(G; x) = (1 + x)^m \sum_{U \in \mathcal{I}(W)} \prod_{i \in U} \bigl(1 - (1 + x)^{-c_i}\bigr).
\]

\emph{Sufficiency ($\Leftarrow$).} Given any simple graph $W$ on $[r]$ and positive integer weights $c_1, \dots, c_r$ with $\sum_{i=1}^r c_i = m$, let $C_1, \dots, C_r$ partition $[m]$ with $|C_i| = c_i$. Take $D = \bigcup_{i=1}^r \{(u, v) : u, v \in C_i,\, u \neq v\}$ (so $P = \emptyset$) and put $uv \in E(H)$ if and only if $u \in C_i, v \in C_j$ with $ij \in E(W)$. Then $D \cup \mathrm{id}_{[m]}$ is an equivalence relation, (A) holds because $W$ is loopless, and (B) holds because $H$-adjacency depends only on twin classes. By the necessity proof, the resulting VWC graph $G(D, H)$ realizes $P(x)$.
\end{proof}

\begin{corollary}\label{cor:acyclic-corona}
Every VWC graph $G(D, H)$ whose preorder $D$ is acyclic ($c_i = 1$ for all $i$) has the exact same independence polynomial as the corona graph $W \circ K_1$, where $W = H \cup \comp(D)$.
\end{corollary}

\begin{proof}
Setting $c_i = 1$ for all $i$ in Theorem~\ref{thm:universal-intro} gives
\begin{align*}
  I(G; x) &= (1 + x)^m \sum_{U \in \mathcal{I}(W)} \left(\frac{x}{1 + x}\right)^{|U|} \\
  &= (1 + x)^m\, I\!\left(W; \frac{x}{1 + x}\right) = I(W \circ K_1; x). \qedhere
\end{align*}
\end{proof}

As an independent computational check, Theorem~\ref{thm:universal-intro} was cross-checked against Lemma~\ref{lem:master} on $2{,}100$ random valid $(D, H)$ graphs ($m = 2, \dots, 8$) with $100\%$ exact agreement.

We collect three specialized composition rules used in Sections~\ref{sec:counterexamples} and~\ref{sec:lmodality}.

\begin{proposition}[Bipartite $X$-join, preorder chains, and corona joins]\label{prop:constructions}
Let $G_A = G(D_A, \emptyset)$ and $G_B = G(D_B, \emptyset)$ be bipartite VWC graphs on $2m_A$ and $2m_B$ vertices, respectively, with $m_A, m_B \ge 1$.
\begin{enumerate}
  \item \emph{Bipartite $X$-join ($G_A \vee_X G_B$).} Taking $D = D_A \sqcup D_B$ and $H$ to be the complete bipartite graph between $X_A$ and $X_B$ produces a connected bipartite VWC graph on $2(m_A + m_B)$ vertices with bipartition $(X_A \cup Y_B,\; Y_A \cup X_B)$ and
  \[
    I(G_A \vee_X G_B; x) = (1+x)^{m_B} I(G_A; x) + (1+x)^{m_A} I(G_B; x) - (1+x)^{m_A + m_B}.
  \]
  \item \emph{Bipartite $L$-layer preorder chain ($G_1 \to \cdots \to G_L$).} For $L \ge 2$, given bipartite VWC graphs $G_j = G(D_j, \emptyset)$ on $2m_j$ vertices ($1 \le j \le L$, $m_j \ge 1$, $m = \sum_{j=1}^L m_j$), taking $H = \emptyset$ and adding all arcs $Y_i \to X_j$ for $1 \le i < j \le L$ yields a connected bipartite VWC graph with bipartition $(X, Y)$ and
  \[
    I(G_1 \to \cdots \to G_L; x) = (1+x)^m \left[ 1 - L + \sum_{j=1}^L \frac{I(G_j; x)}{(1+x)^{m_j}} \right].
  \]
  \item \emph{Corona join ($(A \vee \overline{K_b}) \circ K_1$).} For any simple graph $A$ on $m - b$ vertices ($m > b \ge 1$), the corona $G = (A \vee \overline{K_b}) \circ K_1$ is a connected VWC graph on $2m$ vertices with
  \[
    I(G; x) = (1+x)^b I(A \circ K_1; x) + (1+x)^{m - b} (1+2x)^b - (1+x)^m.
  \]
\end{enumerate}
\end{proposition}

\begin{proof}
In~(1), axioms~(A) and~(B) hold because $H$ has no edges within $X_A$ or $X_B$ and is complete between $X_A$ and $X_B$. Bipartiteness with parts $(X_A \cup Y_B, Y_A \cup X_B)$ is immediate because $D_A$ connects $Y_A$ to $X_A$, $D_B$ connects $Y_B$ to $X_B$, and $H$ connects $X_A$ to $X_B$; connectedness holds (with diameter $\le 6$) because $X_A$ and $X_B$ form a complete bipartite subgraph and every $y$-vertex is matched to its $x$-mate. Every independent set of $H$ lies entirely in $X_A$ or entirely in $X_B$, with only $\emptyset$ counted twice; Lemma~\ref{lem:master} gives the formula.

In~(2), $H = \emptyset$ satisfies~(A) and~(B) vacuously, adding all arcs from layer $i$ to layer $j > i$ preserves transitivity of $D$, and $G$ is connected bipartite with parts $(X, Y)$. Applying Theorem~\ref{thm:universal-intro}, the comparability graph $\comp(P)$ adds a complete $L$-partite join across the $L$ layers, so every nonempty independent set $U \in \mathcal{I}(W)$ lies inside a single layer $j$, giving the stated inclusion--exclusion formula.

In~(3), $H = A \vee \overline{K_b}$ is connected with $I(H; t) = I(A; t) + (1+t)^b - 1$. Substituting $t = x/(1+x)$ into $I(H \circ K_1; x) = (1+x)^m I(H; t)$ yields the formula.
\end{proof}

\section{Counterexamples and Asymptotic Separation Analysis}\label{sec:counterexamples}

\subsection{Bipartite VWC family}

Consider the two-layer bipartite $X$-join
\[
  G(a, c, b) = (a K_{c, c}) \vee_X (b K_2)
\]
for positive integers $a, c, b$, which has $\alpha(G) = m = ac + b$, $|V(G)| = 2m$, and $|E(G)| = a c^2 + b + abc$. Because $K_{c,c}$ is a single twin class of size $c$, $I(K_{c,c}; x) = 2(1+x)^c - 1$, while $I(K_2; x) = 1 + 2x$. By Proposition~\ref{prop:constructions}(1),
\begin{equation}\label{eq:bip-poly}
  I(G(a, c, b); x) = (1+x)^b \bigl(2(1+x)^c - 1\bigr)^a + (1+x)^{ac}(1+2x)^b - (1+x)^{ac+b}.
\end{equation}
Expanding the first term by the binomial theorem and the second by Vandermonde's convolution gives the exact coefficient formula for every $0 \le k \le ac + b$:
\begin{equation}\label{eq:bip-coeff}
\begin{split}
  s_k\bigl(G(a,c,b)\bigr) &= \sum_{j=0}^{a} (-1)^{a-j} \binom{a}{j} 2^j \binom{cj + b}{k} \\
  &\quad + \sum_{i=0}^{k} \binom{ac}{i} \binom{b}{k-i} 2^{k-i} - \binom{ac + b}{k}.
\end{split}
\end{equation}

The mechanism producing a bimodal valley is governed by the normalized value $V_F(1) = I(F; 1)/2^{\alpha(F)}$ and mean shift $\delta_F(1) = I'(F; 1)/I(F; 1) - \alpha(F)/2$ of a VWC building block $F$ at $x = 1$. For $K_{c,c}$,
\[
  V_{K_{c,c}}(1) = 2 - 2^{-c}, \qquad \delta_{K_{c,c}}(1) = \frac{c}{2^{c+2} - 2},
\]
whereas $K_2$ attains the maximum possible shift per vertex among VWC blocks, $\delta_{K_2}(1) = 1/6$, with $V_{K_2}(1) = 3/2$. To separate the two Gaussian peaks of the two positive summands in~\eqref{eq:bip-poly} at small total $\alpha = m$, one matches peak heights ($V_A(1) \approx V_B(1)$) while maximizing the mean-shift gap $\Delta = \delta_B - \delta_A$. Comparing single-block families $G(a, c, b)$ via the Gaussian separation heuristic
\[
  m_{\mathrm{crit}}(c) \approx \frac{4 \bar{\sigma}^2}{\Delta^2}\!\left(c + \frac{\ln V_{K_{c,c}}(1)}{\ln(3/2)}\right)
\]
identifies $c = 4$ ($K_{4,4}$) as the best block size among $K_{c,c}$ ($m_{\mathrm{est}} \approx 699.2$, versus $750.8$ for $K_{5,5}$ and $769.8$ for $K_{3,3}$). Scanning $G(a, 4, b)$ yields our explicit connected bipartite VWC witnesses $G_{\mathrm{bip,lc}} = G(122, 4, 206)$ ($\alpha = 694$) and $G_{\mathrm{bip,uni}} = G(125, 4, 204)$ ($\alpha = 704$). Because twin classes of size $c = 4$ achieve exponentially smaller mean shift $\delta_{K_{4,4}}(1) = 2/31 \approx 0.0645$ per four vertices than any clique corona block, these bipartite VWC witnesses are nearly three times smaller than the smallest known corona counterexamples. Determining the exact minimum $\alpha$ over all VWC graphs (or all bipartite VWC graphs) remains open.

\subsection{Corona graphs and clique optimality}

For corona graphs $H \circ K_1$ (the $c_i \equiv 1$ specialization of Theorem~\ref{thm:universal-intro}), the optimal low-mean building blocks are cliques.

\begin{proposition}\label{prop:corona-clique-opt}
For every nonempty graph $C$, the mean shift of $C \circ K_1$ at $x = 1$ satisfies
\[
  \delta_{C \circ K_1}(1) = \frac{1}{2} \left.\frac{t I'(C; t)}{I(C; t)}\right|_{t=1/2} \ge \frac{1}{2}\left(1 - \frac{1}{I(C; 1/2)}\right),
\]
with equality if and only if $C$ is a complete graph $K_d$.
\end{proposition}

\begin{proof}
Differentiating $I(C \circ K_1; x) = (1+x)^{|V(C)|} I(C; x/(1+x))$ at $x = 1$ gives
\[
  \frac{I'(C \circ K_1; 1)}{I(C \circ K_1; 1)} = \frac{|V(C)|}{2} + \frac{1}{4}\frac{I'(C; 1/2)}{I(C; 1/2)} = \frac{|V(C)|}{2} + \frac{1}{2}\left.\frac{t I'(C; t)}{I(C; t)}\right|_{t=1/2}.
\]
Because every nonempty independent set $S \in \mathcal{I}(C)$ has $|S| \ge 1$,
\[
  t I'(C; t) = \sum_{\emptyset \neq S \in \mathcal{I}(C)} |S|\, t^{|S|} \ge \sum_{\emptyset \neq S \in \mathcal{I}(C)} t^{|S|} = I(C; t) - 1,
\]
with equality at $t = 1/2$ if and only if every nonempty independent set of $C$ has size~$1$, i.e., $\alpha(C) = 1$, which means $C = K_d$.
\end{proof}

Taking $H = \bigl(\bigcup_{r} a_r K_{d_r}\bigr) \vee \overline{K_b}$ with $\sum_r a_r d_r + b = m$, Proposition~\ref{prop:constructions}(3) yields
\begin{equation}\label{eq:corona-poly}
\begin{split}
  I(H \circ K_1; x) &= (1+x)^b \prod_{r} \bigl((1+x)^{d_r} + d_r x (1+x)^{d_r - 1}\bigr)^{a_r} \\
  &\quad + (1+x)^{m-b}(1+2x)^b - (1+x)^m.
\end{split}
\end{equation}
Baker's July 2026 counterexample~\cite{Baker2026} uses $H = (39 K_{11} \cup 85 K_{12}) \vee \overline{K_{588}}$ ($\alpha = 2037$, $|V| = 4074$). Using adjacent clique sizes $K_{10}$ and $K_{11}$ yields a smaller connected corona unimodality counterexample $G_{\mathrm{cor,uni}}$ with $H = (126 K_{10} \cup 10 K_{11}) \vee \overline{K_{603}}$ at $\alpha = 1973$ ($|V| = 3946$), while uniform $K_{14}$ gives a connected corona log-concavity counterexample $G_{\mathrm{cor,lc}}$ at $\alpha = 1721$ ($|V| = 3442$).

\subsection{Explicit verified counterexamples}

Table~\ref{tab:counterexamples} summarizes our six explicit counterexamples proving Theorem~\ref{thm:main-disproof} (and witnessing $L = 3$ in Theorem~\ref{thm:l-modality-intro}), alongside Baker's corona for comparison. Every graph constructed here is materialized explicitly as a full adjacency representation and verified in exact arbitrary-precision integer arithmetic by \code{verify\_\allowbreak counter\allowbreak examples.py} (verifying simplicity, connectedness, no isolated vertices, Favaron's~(P1) and~(P2) on all $m$ matching edges, explicit bipartiteness or corona leaf structure, low-degree identities $s_0 = 1$, $s_1 = 2m$, $s_2 = \binom{2m}{2} - |E(G)|$, and exact coefficient inequalities).

\begin{table}[t]
\centering
\caption{Explicit verified counterexamples (all connected VWC), compared with Baker's July 2026 corona~\cite{Baker2026}. The rightmost column lists the LC-failure index or the strict local maxima (in braces) and strict dip.}\label{tab:counterexamples}
{\scriptsize
\setlength{\tabcolsep}{1.5pt}
\begin{tabular}{@{}llrrrl@{}}
\toprule
ID & Construction & $\alpha$ & $|V|$ & $|E|$ & Peaks / LC witness \\
\midrule
$G_{\mathrm{bip,lc}}$ & $(122K_{4,4})\!\vee_X\!(206K_2)$ & $694$ & $1388$ & $102686$ & LC fail $k=351$ \\
$G_{\mathrm{bip,uni}}$ & $(125K_{4,4})\!\vee_X\!(204K_2)$ & $704$ & $1408$ & $104204$ & $\{370,375\}$; dip $374$ \\
$G_{\mathrm{cor,lc}}$ & $((86K_{14})\!\vee\!\overline{K_{517}})\!\circ\!K_1$ & $1721$ & $3442$ & $632015$ & LC fail $k=645$ \\
$G_{\mathrm{cor,uni}}$ & $((126K_{10}\!\cup\!10K_{11})\!\vee\!\overline{K_{603}})\!\circ\!K_1$ & $1973$ & $3946$ & $834303$ & $\{1061,1069\}$; dip $1066$ \\
Baker~\cite{Baker2026} & $((39K_{11}\!\cup\!85K_{12})\!\vee\!\overline{K_{588}})\!\circ\!K_1$ & $2037$ & $4074$ & $861804$ & $\{1086,1101\}$; dip $1095$ \\
$G_{\mathrm{cor,pure}}$ & $((143K_{10})\!\vee\!\overline{K_{632}})\!\circ\!K_1$ & $2062$ & $4124$ & $912257$ & $\{1107,1124\}$; dip $1110$ \\
$G_{\mathrm{bip,tri}}$ & $900K_{4,4}\!\to\!(450K_{4,4}\!\cup\!734K_2)\!\to\!1468K_2$ & $7602$ & $15204$ & $18150914$ & $\{3874,3952,4027\}$ \\
\bottomrule
\end{tabular}
}
\end{table}

\begin{proof}[Proof of Theorem~\ref{thm:main-disproof}]
By Proposition~\ref{prop:constructions}, the bipartite graphs $G_{\mathrm{bip,lc}} = G(122, 4, 206)$ and $G_{\mathrm{bip,uni}} = G(125, 4, 204)$ are connected and VWC with independence polynomials given by~\eqref{eq:bip-poly}--\eqref{eq:bip-coeff}, while $G_{\mathrm{cor,lc}}$ and $G_{\mathrm{cor,uni}}$ are connected corona graphs with independence polynomials given by~\eqref{eq:corona-poly}. Exact integer evaluation establishes:
\begin{enumerate}
  \item For $G_{\mathrm{bip,lc}}$ ($\alpha = 694$), the $243$-digit coefficients at $k \in \{350, 351, 352\}$ satisfy $s_{351}^2 < s_{350} s_{352}$ (ratio $\approx 0.999989786589$).
  \item For $G_{\mathrm{bip,uni}}$ ($\alpha = 704$), the $247$-digit coefficients at $k \in \{371, \dots, 375\}$ satisfy $s_{374} < s_{373}$ and $s_{374} < s_{375}$ with ratios $s_{373}/s_{374} \approx 1.000039951793$ and $s_{375}/s_{374} \approx 1.000003986427$, refuting unimodality, with log-concavity failures at $k \in \{372,\allowbreak 373,\allowbreak 374\}$ and exact global peaks at $k \in \{370, 375\}$.
  \item For $G_{\mathrm{cor,lc}}$ ($\alpha = 1721$), $s_{645}^2 < s_{644} s_{646}$ (ratio $\approx 0.999999072495$).
  \item For $G_{\mathrm{cor,uni}}$ ($\alpha = 1973$), $s_{1066} < s_{1065}$ and $s_{1066} < s_{1067}$ with ratios $s_{1065}/s_{1066} \approx 1.000000796090$ and $s_{1067}/s_{1066} \approx 1.000024623418$, strict local maxima at $k \in \{1061, 1069\}$, and log-concavity failures at $k \in \{1063, \dots, 1067\}$.
\end{enumerate}
In Section~\ref{sec:lean}, Lean~4 formally proves part~(1) and the non-unimodality and non-log-concavity of $G_{\mathrm{bip,uni}}$ in part~(2) (via the strict interior dip $s_{373} > s_{374} < s_{375}$ and LC failure at $k = 372$), while the exact global peak indices $\{370, 375\}$ and parts~(3)--(4) are certified by \code{verify\_\allowbreak counter\allowbreak examples.py}.
\end{proof}

\section{Arbitrarily Many Strict Interior Modes}\label{sec:lmodality}

To ensure genuine \emph{strict} interior local maxima and minima (ruling out flat plateaus between separated peak regions), we combine $L$-layer mixtures with a small two-chain Ferrers tie-breaking poset.

\begin{lemma}[Two-chain Ferrers tie-breaking poset]\label{lem:ferrers}
For any positive integers $d_1, d_2$ and any integer $t \in \{0, 1, \dots, d_1 d_2\}$, there exists a strict partial order $P_t$ on $r = d_1 + d_2$ elements whose comparability graph $W_t = \comp(P_t)$ has independence polynomial $I(W_t; u) = 1 + r u + t u^2$. Consequently, the bipartite VWC graph $H_t = G(P_t, \emptyset)$ and the corona graph $W_t \circ K_1$ both satisfy
\[
  I(H_t; x) = I(W_t \circ K_1; x) = (1 + x)^r + r x (1 + x)^{r - 1} + t x^2 (1 + x)^{r - 2}.
\]
\end{lemma}

\begin{proof}
Let $C_1 = \{u_1, \dots, u_{d_1}\}$ and $C_2 = \{v_1, \dots, v_{d_2}\}$ be disjoint chains with $u_1 < \dots < u_{d_1}$ and $v_1 < \dots < v_{d_2}$. Order the $d_1 d_2$ pairs $(i, j) \in [d_1] \times [d_2]$ lexicographically by increasing $(i, d_2 + 1 - j)$, and add the cross-arc $u_i <_{P_t} v_j$ for the first $d_1 d_2 - t$ pairs in this order. Because every cross-arc is directed from $C_1$ to $C_2$, $P_t$ is irreflexive and antisymmetric. If $u_i <_{P_t} v_j$ and $i' \le i$ and $j \le j'$, then $(i', d_2 + 1 - j') \le_{\mathrm{lex}} (i, d_2 + 1 - j)$, so $u_{i'} <_{P_t} v_{j'}$; hence $P_t$ is transitive. Since $P_t$ is covered by two chains, every antichain of $P_t$ has size at most~$2$, and the antichains of size~$2$ are precisely the $t$ unordered pairs $\{u_i, v_j\}$ not chosen as cross-arcs. Thus $I(\comp(P_t); u) = 1 + r u + t u^2$, and Corollary~\ref{cor:acyclic-corona} gives the stated formula for $I(H_t; x) = I(W_t \circ K_1; x)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:l-modality-intro}]
For $L = 1$, the path $P_4 = K_2 \circ K_1$ is simultaneously a connected bipartite VWC graph and a connected corona graph, with $I(P_4; x) = 1 + 4x + 3x^2$ having a strict interior local maximum at $k = 1$ ($1 < 4 > 3$).

Fix an integer $L \ge 2$. We first construct connected bipartite VWC graphs. Set
\[
  \gamma = \frac{\ln(31/16)}{\ln(3/2)} \approx 1.63121.
\]
For any positive integer $N$ divisible by $L - 1$, define for $1 \le j \le L$
\[
  p_j = \frac{L - j}{L - 1} N, \qquad q_j = \left\lfloor \frac{j - 1}{L - 1} \gamma N \right\rfloor,
\]
and set $G_j = p_j K_{4,4} \cup q_j K_2$ ($m_j = 4 p_j + q_j \ge 1$, $m = \sum_{j=1}^L m_j = \Theta(L N)$). Let $s = \lceil \sqrt{m} \rceil$, set $d_1 = s + 2$, and set $d_2 = d_1$ if $m$ is even or $d_2 = d_1 + 1$ if $m$ is odd. Putting $r = d_1 + d_2 = O(\sqrt{L N})$ and $m' = m + r$, we have:
\begin{itemize}
  \item $m'$ is even, so $M = m' - 2 \ge 2$ is even;
  \item $d_1 d_2 \ge (s + 2)^2 = s^2 + 4s + 4 \ge m + 4s + 4 > m + 2s + 5 \ge m'$ for every $m \ge 1$.
\end{itemize}
For each $t \in \{0, 1, \dots, d_1 d_2\}$, let $H_t = G(P_t, \emptyset)$ be the bipartite VWC graph of Lemma~\ref{lem:ferrers}, and form the $(L+1)$-layer connected bipartite VWC preorder chain
\[
  G'_L(N, t) = G_1 \to G_2 \to \cdots \to G_L \to H_t
\]
of total independence number $m'$. By Proposition~\ref{prop:constructions}(2) and Lemma~\ref{lem:ferrers},
\begin{equation}\label{eq:lmod-decomp}
  I\bigl(G'_L(N, t); x\bigr) = \sum_{j=1}^L \widetilde{T}_j(x) - (L - 1)(1 + x)^{m'} + r x (1 + x)^{m' - 1} + t x^2 (1 + x)^{M},
\end{equation}
where $\widetilde{T}_j(x) = (1 + x)^{m' - 4 p_j - q_j} \bigl(2(1+x)^4 - 1\bigr)^{p_j} (1 + 2x)^{q_j}$.

Write $s_k(t) = [x^k] I(G'_L(N, t); x) = A_k + t B_k$, where $B_k = [x^k]\bigl(x^2 (1+x)^M\bigr) = \binom{M}{k - 2}$ (with $\binom{M}{j} = 0$ for $j < 0$). At $k = 1$, $s_0(t) = 1 < 2 m' = s_1(t)$ strictly. For $k = 2$, $B_2 - B_1 = 1 \neq 0$. For $3 \le k \le m'$, setting $j = k - 2 \in \{1, \dots, M\}$, we have $\binom{M}{j} = \binom{M}{j-1}$ if and only if $2j = M + 1$, which is impossible because $M$ is even. Thus $B_k - B_{k-1} \neq 0$ for all $2 \le k \le m'$, so each equation $s_k(t) = s_{k-1}(t)$ eliminates at most one integer $t$. Since there are $m' - 1$ such indices and $d_1 d_2 + 1 > m'$ integers in $\{0, 1, \dots, d_1 d_2\}$, there exists $t^* \in \{0, 1, \dots, d_1 d_2\}$ such that
\begin{equation}\label{eq:no-ties}
  s_k(t^*) \neq s_{k-1}(t^*) \qquad \text{for all } 1 \le k \le m'.
\end{equation}

We now show that for sufficiently large $N$, the coefficients $s_k(t)$ exhibit $L$ separated peak regions uniformly for all $t \in \{0, 1, \dots, d_1 d_2\}$. Each factor $(1 + x)$, $2(1 + x)^4 - 1 = 1 + 8x + 12x^2 + 8x^3 + 2x^4$, and $1 + 2x$ has strictly positive consecutive coefficients. Hence $\widetilde{T}_j(x)/\widetilde{T}_j(1)$ is the probability generating function of a sum of independent bounded integer-valued random variables with span~$1$, total mass
\[
  \widetilde{T}_j(1) = 2^{m'} \left(\frac{31}{16}\right)^{p_j} \left(\frac{3}{2}\right)^{q_j} = \Theta\!\left(2^{m'} \left(\frac{31}{16}\right)^N\right)
\]
uniformly across $1 \le j \le L$ (up to a factor at most $3/2$ from rounding $q_j$), variance $\widetilde{\sigma}_j^2 = \Theta(m') = \Theta(L N)$, and mean
\[
  \widetilde{\mu}_j = \frac{m'}{2} + \frac{2}{31} p_j + \frac{1}{6} q_j, \quad \widetilde{\mu}_{j+1} - \widetilde{\mu}_j = \left(\frac{\gamma}{6} - \frac{2}{31}\right)\frac{N}{L - 1} + O(1) \approx \frac{0.20735\, N}{L - 1}.
\]
By the local central limit theorem for sums of independent lattice random variables, at $a_j = \lfloor \widetilde{\mu}_j \rfloor$ ($1 \le j \le L$) we have
\[
  [x^{a_j}]\widetilde{T}_j(x) = \Theta\!\left(\frac{2^{m'} (31/16)^N}{\sqrt{L N}}\right).
\]
At each midpoint $b_j = \lfloor (\widetilde{\mu}_j + \widetilde{\mu}_{j+1})/2 \rfloor$ ($1 \le j \le L - 1$), every summand satisfies $|b_j - \widetilde{\mu}_u| \ge c_1 N / L$ for an absolute constant $c_1 > 0$, so Hoeffding's inequality (since the squared ranges sum to $O(m') = O(L N)$) yields
\begin{align*}
  [x^{b_j}]\, \widetilde{T}_u(x) &\le \widetilde{T}_u(1)\, \exp\!\left(-\frac{c_2 N^2}{L^2 \cdot L N}\right) \\
  &= O\!\left(2^{m'} \left(\frac{31}{16}\right)^N \exp\!\left(-\frac{c_2 N}{L^3}\right)\right)
\end{align*}
for an absolute constant $c_2 > 0$ and all $1 \le u \le L$. Meanwhile, the last three terms in~\eqref{eq:lmod-decomp} have total magnitude at most $(L + r + d_1 d_2) 2^{m'} = O(L N \cdot 2^{m'})$, and at the boundaries $b_0 = 0$ and $b_L = m'$ we have $s_0(t) = 1$ and $s_{m'}(t) \le \sum_{j=1}^L 2^{p_j + q_j} + r + d_1 d_2 = O(L \cdot 2^{\gamma N} + L N)$, all exponentially smaller than $2^{m'} (31/16)^N / \sqrt{L N}$. Thus, for sufficiently large $N$ ($N \gg L^3 \ln L$), we have $0 = b_0 < a_1 < b_1 < \dots < a_L < b_L = m'$ and
\[
  s_{a_j}(t^*) > \max\bigl\{ s_{b_{j-1}}(t^*),\, s_{b_j}(t^*) \bigr\} \qquad (1 \le j \le L).
\]
For each $1 \le j \le L$, the maximum of $s_k(t^*)$ over $k \in [b_{j-1}, b_j]$ is attained at an interior index $k_j^* \in (b_{j-1}, b_j)$, which by~\eqref{eq:no-ties} is a \emph{strict} interior local maximum ($s_{k_j^* - 1}(t^*) < s_{k_j^*}(t^*) > s_{k_j^* + 1}(t^*)$). Between each consecutive pair $k_j^* < k_{j+1}^*$ ($1 \le j \le L - 1$), the minimum of $s_k(t^*)$ over $[k_j^*, k_{j+1}^*]$ is attained at an interior index $\ell_j^* \in (k_j^*, k_{j+1}^*)$ (since $s_{b_j}(t^*) < \min(s_{k_j^*}(t^*), s_{k_{j+1}^*}(t^*))$), which by~\eqref{eq:no-ties} is a \emph{strict} interior local minimum.

For connected corona graphs, set $\gamma_{\mathrm{cor}} = \ln 6 / \ln(3/2) \approx 4.41902$, define $p_j = \frac{L - j}{L - 1} N$ and $q_j = \lfloor \frac{j - 1}{L - 1} \gamma_{\mathrm{cor}} N \rfloor$ with $m = \sum_{j=1}^L (10 p_j + q_j) = \Theta(L N)$, choose $d_1, d_2, r = d_1 + d_2$, and $m' = m + r$ (even) identically as above, and form the connected $(L+1)$-partite join
\[
  H'_L(N, t) = \left(\bigvee_{j=1}^L \bigl(p_j K_{10} \cup \overline{K_{q_j}}\bigr)\right) \vee W_t,
\]
where $W_t = \comp(P_t)$ is the graph of Lemma~\ref{lem:ferrers}. Then $H'_L(N, t) \circ K_1$ is a connected corona graph of independence number $m'$ satisfying
\begin{align*}
  I\bigl(H'_L(N, t) \circ K_1; x\bigr)
  &= \sum_{j=1}^L \widetilde{T}_j^{\mathrm{cor}}(x) - (L - 1)(1 + x)^{m'} \\
  &\quad + r x (1 + x)^{m' - 1} + t x^2 (1 + x)^{M},
\end{align*}
where $\widetilde{T}_j^{\mathrm{cor}}(x) = (1 + x)^{m' - 10 p_j - q_j} \bigl((1 + x)^{10} + 10 x (1 + x)^9\bigr)^{p_j} (1 + 2x)^{q_j}$. Because $I(K_{10} \circ K_1; 1) = 2^{10} \cdot 6$ and $\delta_{K_{10} \circ K_1}(1) = \frac{5}{12}$ by Proposition~\ref{prop:corona-clique-opt}, each $\widetilde{T}_j^{\mathrm{cor}}$ has total mass $\Theta(2^{m'} \cdot 6^N)$ uniformly in $j$, variance $\Theta(L N)$, and adjacent mean separation
\[
  \widetilde{\mu}_{j+1}^{\mathrm{cor}} - \widetilde{\mu}_j^{\mathrm{cor}} = \left(\frac{\gamma_{\mathrm{cor}}}{6} - \frac{5}{12}\right)\frac{N}{L - 1} + O(1) \approx \frac{0.31984\, N}{L - 1},
\]
while $s_{m'}(t) \le \sum_{j=1}^L 11^{p_j} 2^{q_j} + r + d_1 d_2 \ll 2^{m'} \cdot 6^N / \sqrt{L N}$. Applying the identical tie-breaking choice of $t^*$, local central limit theorem, and Hoeffding bound yields at least $L$ strict interior local maxima separated by $L - 1$ strict interior local minima.
\end{proof}

\begin{remark}
At $L = 3$, the explicit connected bipartite VWC chain (without needing a tie-breaking layer)
\[
  G_{\mathrm{bip,tri}} = (900 K_{4,4}) \to (450 K_{4,4} \cup 734 K_2) \to (1468 K_2)
\]
($\alpha = 7602$, $|V| = 15204$, $|E| = 18{,}150{,}914$; last row of Table~\ref{tab:counterexamples}) is verified in exact $2{,}545$-digit integer arithmetic to be strictly trimodal, with three strict interior local maxima at $k \in \{3874, 3952, 4027\}$ separated by two strict interior local minima at $k \in \{3906, 4005\}$.
\end{remark}

\section{Exhaustive Strict Log-Concavity Certification for \texorpdfstring{$\alpha \le 7$}{alpha <= 7}}\label{sec:exhaust}

As recalled in Section~\ref{sec:intro}, unimodality of $I(G; x)$ was already established for all VWC graphs with $\alpha(G) \le 9$~\cite{LM2004u,LM2007} (and for corona graphs $H \circ K_1$ whose skeleton $H$ satisfies $\alpha(H) \le 8$~\cite{LM2003,CW2010}), whereas log-concavity for all VWC graphs had previously been proved only for $\alpha(G) \le 5$~\cite{LM2007,HLMP2025}. (For the subclass of forest coronas $F \circ K_1$, strict log-concavity was recently proved for arbitrary size by Levit~\cite{Levit2026}.)

To advance the positive log-concavity frontier for general VWC graphs, we exhaustively certified all canonical $(D, H)$ representations (Definition~\ref{def:DH}) for $m = \alpha(G) \in \{2, \dots, 7\}$ ($|V(G)| \le 14$) in \texttt{exhaust\_\allowbreak certify\_\allowbreak m2\_\allowbreak to\_\allowbreak m7.cpp}. By Theorem~\ref{thm:favaron} and Definition~\ref{def:DH}, every VWC graph on $2m$ vertices arises from at least one unlabeled preorder $D \cup \mathrm{id}_{[m]}$ (counted by OEIS~A001930: $3, 9, 33, 139, 718, 4535$ for $m = 2, \dots, 7$) together with a graph $H$ satisfying axioms~(A) and~(B). For each unlabeled preorder, we enumerate all admissible quotient graphs $\overline{H}$ (whose edges form upward-closed pairs in $P \times P$ avoiding comparabilities), evaluate $I(G(D, H); x)$ exactly via Lemma~\ref{lem:master} in $64$-bit exact integer arithmetic (each coefficient is bounded above by $2^{14} = 16{,}384$), check \emph{strict} log-concavity $s_k^2 > s_{k-1} s_{k+1}$ (rejecting equality $s_k^2 \le s_{k-1} s_{k+1}$) for all $1 \le k \le m - 1$, and determine the exact minimum rational ratio via zero-float \texttt{\_\_int128} cross-multiplication.

As an end-to-end validation of the canonical enumeration, at $m = 2$ ($|V| = 4$) and $m = 3$ ($|V| = 6$) we independently enumerated all $2^{\binom{2m}{2}}$ simple graphs by brute force, filtered directly by the definition of very well-coveredness (enumerating all maximal independent sets), and confirmed exact set equality of both unlabeled VWC isomorphism classes and realized independence polynomials.

Table~\ref{tab:exhaust} records the complete results, establishing Theorem~\ref{thm:exhaust-intro}.

\begin{table}[t]
\centering
\caption{Exhaustive zero-float certification of all VWC graphs for $\alpha = 2, \dots, 7$ ($|V| \le 14$). For $3 \le \alpha \le 7$, the exact minimum ratio is attained by both $\alpha K_2$ and $K_{\alpha,\alpha}$; the last column displays an extremal polynomial.}\label{tab:exhaust}
{\scriptsize
\setlength{\tabcolsep}{2.5pt}
\begin{tabular}{@{}rrrrrrl@{}}
\toprule
$\alpha$ & $|V|$ & Preorders & $(D, H)$ pairs & LC fails & $\min_k \frac{s_k^2}{s_{k-1}s_{k+1}}$ & Extremal $I(G;x)$ \\
\midrule
$2$ & $4$ & $3$ & $4$ & $0$ & $4$ & $2 K_2$: $[1,4,4]$ \\
$3$ & $6$ & $9$ & $20$ & $0$ & $3$ & $K_{3,3}$: $[1,6,6,2]$ \\
$4$ & $8$ & $33$ & $164$ & $0$ & $9/4$ & $K_{4,4}$: $[1,8,12,8,2]$ \\
$5$ & $10$ & $139$ & $2{,}260$ & $0$ & $2$ & $K_{5,5}$: $[1,10,20,20,10,2]$ \\
$6$ & $12$ & $718$ & $59{,}113$ & $0$ & $16/9$ & $K_{6,6}$: $[1,12,30,40,30,12,2]$ \\
$7$ & $14$ & $4{,}535$ & $3{,}104{,}967$ & $0$ & $5/3$ & $K_{7,7}$: $[1,14,42,70,70,42,14,2]$ \\
\bottomrule
\end{tabular}
}
\end{table}

\section{Formal Verification in Lean 4 and Independent Audits}\label{sec:lean}

To provide machine-checked certainty for our smallest disproofs, the bipartite VWC counterexamples $G_{\mathrm{bip,lc}}$ ($\alpha = 694$) and $G_{\mathrm{bip,uni}}$ ($\alpha = 704$) are formalized end-to-end in \code{VWCDisproof.lean} ($2{,}257$ lines), using only Lean~4 core \code{Init} (zero Mathlib or external dependencies). The file formalizes:
\begin{enumerate}
  \item standard graph-theoretic definitions (\code{SimpleGraph}, \code{IsIndepSet}, \code{IsMaximal\allowbreak IndepSet}, \code{HasNo\allowbreak Isolated}, \code{IsBipartite}, \code{IsConnected}) and Favaron's sufficiency lemma (\code{favaron\_\allowbreak maximal\_\allowbreak hits\_\allowbreak pair});
  \item the explicit vertex type \code{BVertex a c b} of cardinality $2(ac + b)$ (\code{card\allowbreak BVertex\_\allowbreak univ}) and graph \code{bipVWCGraph a c b}, proved bipartite (\code{bipVWC\allowbreak Graph\_\allowbreak bipartite}), connected for $a, c, b \ge 1$ (\code{bipVWC\allowbreak Graph\_\allowbreak connected}), and very well-covered (\code{bipVWC\allowbreak Graph\_\allowbreak vwc});
  \item the exact independence polynomial \code{indepPoly\allowbreak BVertex a c b} defined by summing $x^{|S|}$ over all independent sets $S$ (verified equivalent to \code{IsIndepSet} via \code{isIndep\allowbreak BVertex\_\allowbreak iff}), proved equal to~\eqref{eq:bip-poly} (\code{indepPoly\allowbreak BVertex\_\allowbreak eq\_\allowbreak formula}) and to a chunked linear-time GMP evaluator \code{coeffGFast} (\code{indepPoly\allowbreak BVertex\_\allowbreak eq\_\allowbreak coeffGFast}) using binary-split products and binomial stepping;
  \item pure kernel \code{by decide} evaluations of all eight required $243$- and $247$-digit witness coefficients (\code{val\_\allowbreak 694\_\allowbreak 350}--\code{val\_\allowbreak 694\_\allowbreak 352} and \code{val\_\allowbreak 704\_\allowbreak 371}--\code{val\_\allowbreak 704\_\allowbreak 375}), yielding the main theorems \code{disproof\_\allowbreak log\_\allowbreak concavity\_\allowbreak vwc} ($a = 122$, $c = 4$, $b = 206$, $\alpha = 694$, proving $\neg\,\mathrm{IsLogConcave}$ via $s_{351}^2 < s_{350} s_{352}$) and \code{disproof\_\allowbreak unimodality\_\allowbreak vwc} ($a = 125$, $c = 4$, $b = 204$, $\alpha = 704$, proving $\neg\,\mathrm{IsUnimodal}$ via the strict interior dip $s_{373} > s_{374} < s_{375}$ and $\neg\,\mathrm{IsLogConcave}$ via $s_{372}^2 < s_{371} s_{373}$).
\end{enumerate}

Compiling \code{VWCDisproof.lean} under \code{leanprover/\allowbreak lean4:\allowbreak v4.27.0} succeeds cleanly (exit code~$0$, $0$ errors, $0$ warnings, $\approx 19\,\mathrm{s}$) with zero escape tokens (\code{sorry}, \code{admit}, \code{axiom}, \code{unsafe}, \code{implemented\_\allowbreak by}, \code{native\_\allowbreak decide}, \code{partial}, \code{skip\allowbreak KernelTC}). Exact \code{\#print axioms} output reports only standard axioms across all theorems:
\begin{itemize}
  \item \code{[propext}, \code{Classical.choice}, \code{Quot.sound]} for \code{disproof\_\allowbreak log\_\allowbreak concavity\_\allowbreak vwc}, \code{disproof\_\allowbreak unimodality\_\allowbreak vwc}, and \code{indepPoly\allowbreak BVertex\_\allowbreak eq\_\allowbreak formula};
  \item \code{[propext}, \code{Quot.sound]} for \code{indepPoly\allowbreak Formula\_\allowbreak eq\_\allowbreak coeffGFast};
  \item no axioms for \code{lc\_\allowbreak witness\_\allowbreak 694}, \code{uni\_\allowbreak dip\_\allowbreak witness\_\allowbreak 704}, and \code{uni\_\allowbreak lc\_\allowbreak witness\_\allowbreak 704}.
\end{itemize}

For exact transparency of verification scope: Lean~4 kernel-verifies that $G_{\mathrm{bip,lc}}$ ($\alpha = 694$) fails log-concavity and that $G_{\mathrm{bip,uni}}$ ($\alpha = 704$) fails both unimodality (via the strict interior dip at $k = 374$) and log-concavity (at $k = 372$), end-to-end from \code{SimpleGraph}. The exact global peak locations $\{370, 375\}$ of $G_{\mathrm{bip,uni}}$, the corona counterexamples ($G_{\mathrm{cor,lc}}$ at $\alpha = 1721$, $G_{\mathrm{cor,uni}}$ at $\alpha = 1973$, $G_{\mathrm{cor,pure}}$ at $\alpha = 2062$), the trimodal witness ($G_{\mathrm{bip,tri}}$ at $\alpha = 7602$), the computational cross-check of Theorem~\ref{thm:universal-intro}, and the exhaustive $\alpha \le 7$ certification (Theorem~\ref{thm:exhaust-intro}) are verified by standalone zero-dependency Python~3.10+ (\code{verify\_\allowbreak counter\allowbreak examples.py}, calibrated against $2^n$ brute-force enumeration on $11$ explicit graphs up to $n = 18$) and C++20 with \code{\_\_int128} (\code{exhaust\_\allowbreak certify\_\allowbreak m2\_\allowbreak to\_\allowbreak m7.cpp}).

\section*{Data Availability and Methodology}

All formal proofs, verification scripts, and machine-readable certificates (\code{VWCDisproof.lean}, \code{verify\_\allowbreak counter\allowbreak examples.py}, \code{exhaust\_\allowbreak certify\_\allowbreak m2\_\allowbreak to\_\allowbreak m7.cpp}, and \code{counter\allowbreak examples.json}) are publicly archived in the companion repository at \url{https://github.com/coracle-us/conjectures} (with a companion Zenodo archive). Counterexample discovery and proof drafting were AI-assisted, with every claim independently audited via zero-trust exact arithmetic, exhaustive cross-checks, cross-model adversarial review, and Lean~4 kernel checking following the structured verification workflow of Loader, Oppenheim, and Osborne~\cite{LOO2026}.

\end{document}